%% file: article.tex
\documentclass[10pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{mathptmx}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[textwidth=5.5in,textheight=9in]{geometry}
\usepackage{booktabs,tabularx,array,multirow}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{xcolor}
\usepackage{listings}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\usepackage{cleveref}
\usepackage{microtype}

\setlist{nosep,leftmargin=1.6em}

\theoremstyle{definition}
\newtheorem{finding}{Finding}
\newtheorem{rqn}{Research question}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\QQ}{\mathbb Q}

\newcommand{\AAff}{\mathbb A}
\newcommand{\K}[1]{\operatorname K_{#1}}
\newcommand{\KM}[1]{\operatorname K^M_{#1}}
\newcommand{\HB}{\mathrm H}
\newcommand{\cO}{\mathcal O}
\DeclareMathOperator{\Ker}{Ker}
\DeclareMathOperator{\coKer}{coKer}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\cores}{cor}
\DeclareMathOperator{\dtr}{tr.deg}
\newcommand{\dD}{d_D}
\newcommand{\code}[1]{\texttt{#1}}

\title{Correlated critics and silent failures:\\ a controlled audit of open-weight language-model agents\\ on an open problem in Milnor K-theory}
\author{Fr\'ed\'eric D\'eglise\\
CNRS, UMPA (UMR 5669), ENS de Lyon, France\\
\texttt{frederic.deglise@ens-lyon.fr}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We report a controlled experiment in which populations of language-model agents, served from open weights on academic hardware,
 were set to work on an open problem of arithmetic geometry: the vanishing of the rational Milnor $\K3$-group of the function field
 of a curve over a number field. A three-stage pipeline --- blind exploration, attack conditioned on the reported obstacles, adversarial review ---
 was run thirteen times with three models of 8, 27 and 235 billion parameters, for seven million generated tokens;
 six runs completed, five were adjudicated claim by claim by an independent language-model auditor working from the raw artifacts,
 and the last run seeded the review stage with eight claims of known truth value, each examined by three critics.
 The mathematical outcome is null. The experimental outcome is threefold. First, the pipeline failed in seventeen distinct ways
 while every dashboard counter looked healthy, including a run whose agents produced fluent, schema-valid, correctly cited findings
 from an empty reasoning file. Second, the critics reject three of the recurring errors unanimously and accept, just as unanimously,
 the two errors that the problem statement itself invites; replication does not remove an error that the replicas share,
 and a synthesis stage that reads the critics promotes the wrong ones. Third, tripling the population tripled the number of claims and nothing else.
 We argue that verification, not generation, is the scarce resource for such systems, that the serialisation of free reasoning into a schema
 is a second generation rather than a transcription, and that seeded controls with replicated panels are a cheap and informative instrument;
 the artifacts are archived with checksums and a versioned harness.
\end{abstract}

\section{Introduction}\label{sec:intro}

\paragraph{The problem.}
Since 1973 it has been asked, after Bass and Tate, whether the rational Milnor K-theory of a field vanishes above its Kronecker dimension.
 The question is settled in dimension at most one and open beyond, the first unknown case being the function field $L=K(C)$ of a curve $C$
 over a number field $K$, where one asks whether $\KM 3(L)\otimes\QQ=0$. The problem is a conjecture of the author's earlier work
 \cite{Deg24}, where it is the diagonal case of a vanishing conjecture on the motivic cohomology of fields. It has three features that make it
 a good test for automated research: a short and precise statement, a known reduction to concrete symbol computations,
 and no cheap evaluator --- a candidate argument can only be checked by a mathematician, or by a machine reasoning at least as well as one.

\paragraph{The experiment.}
Between 17 and 28 September 2026 we designed, implemented, ran and audited a multi-agent pipeline in which language-model agents,
 served from open weights on a laboratory GPU and two clusters of a national testbed, attacked this problem under nine mathematical strategies.
 The design is that of a \emph{measurement}, not of a solution attempt: its primary observable is the behaviour of the population ---
 whether isolated agents converge on the same obstacle, what they produce when conditioned on that distribution, whether an adversarial stage
 sorts their output --- rather than a success rate. The last of thirteen runs tripled the population and seeded the review stage with
 eight claims whose truth value we knew, each examined by three independent critics, so that the critics themselves could be measured.
 Every completed run was archived with checksums, and five were adjudicated claim by claim by an independent language-model auditor.

\paragraph{What we found.}
Retrospectively, the experiment measured the instrument more than the problem. The pipeline failed silently in seventeen distinct ways,
 several of which no counter could detect: one run serialised confident, correctly cited findings from reasoning files of zero bytes,
 and a client-side fix for that bug then discarded the reasoning of a thinking model whenever a summary was also returned.
 Once the capture was intact, the mathematics was stable and null: the same eight families of errors recur across models and runs,
 and several are invited by the problem statement given to the agents. On the seeded controls the critics were unanimous in both directions ---
 right on the Dirichlet, $\K2$ and cokernel errors, wrong on the two errors the problem statement induces --- and the synthesis stage,
 once it actually read the critics, promoted the wrong ones. Three times the agents gave three times the claims.

\paragraph{Contributions.}
(1) The design of a measurable multi-agent research experiment on an open problem without a cheap evaluator, with a structured output contract,
 automatic defect checks, a tiered audit protocol, and seeded controls with replicated panels (\Cref{sec:design}).
 (2) A working implementation on open weights and academic hardware, with the serving recipes and memory figures that govern such runs (\Cref{sec:setup}).
 (3) A catalogue of seventeen silent failure modes of language-model research pipelines, each with its evidence, detection signal and status (\Cref{sec:failures}).
 (4) The first measurement, on such a pipeline, of the reliability of the critics on controls, of the fidelity of the serialisation step,
 and of the effect of population size (\Cref{sec:results}).
 (5) A record of the mathematical content, null on the conjecture but with a stable catalogue of error families traceable to the problem statement (\Cref{sec:math-results}).
 All artifacts, audits and code are archived with SHA-256 checksums; the supplementary material (\Cref{app:problem}--\Cref{app:code}) gives the details a reviewer needs.

\section{Related work}\label{sec:related}

Setting language models on open mathematical problems is no longer new, and we claim no priority for the idea.
 The clearest successes are closed loops in which a model proposes a construction and a cheap external evaluator scores it:
 the AlphaEvolve study of Georgiev, G\'omez-Serrano, Tao and Wagner \cite{GGTW25} applied such a loop to 67 problems and improved several known optima,
 and the survey of Tzachristas et al.\ \cite{TTS26} concludes that the strongest reported results are those where verification is cheap relative to generation.
 Several multi-agent proof systems released in 2026 attack open problems with populations of specialised agents:
 QED \cite{AYPZ26} separates prover and verifier agents and checks citations; the MechMath Agent Team \cite{CQL+26} orchestrates about twenty sub-agents around a Lean~4 back-end;
 ProofCouncil \cite{SGD+26} uses an author--critic architecture and was evaluated on the First Proof problems \cite{FirstProof}.
 These systems share with ours role-specialised agents, an adversarial critic and a structured output, and differ in three respects:
 they run frontier closed-weight models, they lean on formal verification where they can, and their metric is the number of problems solved.
 Ours runs self-hosted open weights, on a problem where formalisation is out of reach in the short term, and measures the population rather than a success rate.
 We are not aware of a prior systematic, claim-by-claim audit with an independence protocol of the free-text output of such a system,
 nor of a prior measurement of what is lost or added when free reasoning is serialised into a schema; the reader who knows of one should correct us.

\section{The mathematical problem}\label{sec:math}

Let $E$ be a field. Milnor's ring \cite{Mil70} $\KM *(E)$ is the quotient of the tensor algebra of $E^\times$ by the Steinberg relations $a\otimes(1-a)=0$;
 we write $\KM n(E)_\QQ=\KM n(E)\otimes\QQ$ and $\{a_1,\dots,a_n\}$ for symbols. Since the ring is generated in degree one,
 vanishing above a degree $d$ follows from vanishing in the single critical degree $d+1$.
 The \emph{Kronecker dimension} of a finitely generated field $E$ is $\delta(E)=\dtr(E/\QQ)+1$ in characteristic $0$, and the question raised after \cite[5.10]{BT} is
\begin{equation*}
(\mathrm{BT})_E:\qquad \KM n(E)_\QQ=0 \quad\text{for all } n>\delta(E).
\end{equation*}
It holds for $\delta(E)\leq1$: for number fields, $\K2(E)$ is torsion (Garland, Bass--Tate \cite{BassB}) and $\KM n(E)_\QQ=0$ for $n\geq2$;
 for $E=K(t)$, by Milnor's residue sequence. Two facts about a number field $E$ with $r_2(E)$ complex places will be used constantly, and were misremembered constantly by the agents:
\begin{equation}\label{eq:borel}
\KM 2(E)_\QQ=0,\qquad \dim_\QQ \HB^{1,2}(E)=r_2(E),
\end{equation}
where $\HB^{1,2}(E)$ denotes the weight-two part of $\K3(E)_\QQ$, of rank $r_2(E)$ by Borel's computation \cite{Borel}; it is \emph{non-zero} as soon as $E$ has a complex place, e.g.\ $E=\QQ(i)$.

The first unknown case has $\delta=2$ and critical degree $3$. The agents were given two targets:
\begin{itemize}
\item[(T)] $K$ a number field, $C/K$ a smooth projective curve, $L=K(C)$: then $\KM 3(L)_\QQ=0$;
\item[(T2)] the quadratic test case $F=K(t)$, $L=F(\sqrt D)$, $D\in F^\times$ not a square: then $\KM 3(L)_\QQ=0$.
\end{itemize}
Restriction $\KM 3(F)_\QQ\to\KM 3(L)_\QQ$ is injective (since $\cores\circ\res=[L:F]$), so the vanishing over $F$ says nothing about $L$.
 The strategy for (T2), from the author's working note \cite{QuadNote}, has two steps. Let $\sigma$ be the involution, $N$ the norm,
 $U=F^\times\otimes\QQ$ and $V=\Ker(N\otimes\QQ)$ the anti-invariant part of $L^\times\otimes\QQ$.
 \emph{(B1) Two-term presentation.} Positselski's theorem \cite[Th.~9]{Pos05} makes $\KM{\geq1}(L)$ a quadratic module over $\KM *(F)$;
 in degree three, projecting to the anti-invariant part and using $\KM 3(F)_\QQ=0$, one obtains an exact sequence
\begin{equation}\label{eq:B1}
\begin{gathered}
U\otimes\QQ[L\setminus\{0,1\}] \xrightarrow{\ \dD\ } \KM 2(F)_\QQ\otimes V \longrightarrow \KM 3(L)_\QQ \longrightarrow 0,\\
\dD(a \otimes e_x) = \{a, N x\} \otimes \big\langle\tfrac{1-x}{1-\sigma x}\big\rangle - \{a, N(1-x)\} \otimes \big\langle\tfrac{x}{\sigma x}\big\rangle,
\end{gathered}
\end{equation}
where $e_x$ is the free generator attached to $x$ and $\langle u\rangle$ the class of $u$ in $L^\times\otimes\QQ$;
 note that $e_{-1}\neq0$ while $\langle-1\rangle=0$.
 \emph{(B2) Diagonalisation.} For a norm-one field element $u\neq-1$ put $q(u)=u/(1+u)^2\in F^\times$; then the image of $\dD$ is generated by the
 \emph{diagonal} elements $\{a,q(u)\}\otimes\langle u\rangle$, whence the candidate presentation
 $\KM 3(L)_\QQ\simeq(\KM 2(F)_\QQ\otimes V)/\langle\{a,q(u)\}\otimes\langle u\rangle\rangle$. Both steps carry confidence B in the note.
 For the general target (T), \cite[\S5.3]{Deg24} computes the obstruction through the Jacobian $J$ of $C$: there is an exact sequence
\begin{equation}\label{eq:A9}
\bigoplus_{x \in C_{(0)}} \HB^{1,2}(\kappa(x)) \xrightarrow{\ \alpha_C\ } \HB^{1,2}(K,J) \longrightarrow \KM 3(L)_\QQ \longrightarrow 0,
\end{equation}
so that (T) is equivalent to the surjectivity of $\alpha_C$; its local terms are the groups of \eqref{eq:borel}, hence non-zero, and a non-zero middle term does not give a non-zero quotient.
 The note's assessment, transcribed to the agents, is that a proof now needs a new \emph{global} input (a reciprocity, a regulator injectivity, a computation of $\HB^{1,2}(K,J)$),
 and that continuing the local symbol manipulations is unlikely to converge.

\paragraph{The dossier.}
The agents received four Markdown files (19.8~KB): the conjecture with its success criteria (P proof, C counterexample, R strict reduction, N new global input, A audit finding),
 twelve verified facts A1--A12 with confidence labels, the proof state with (B1), (B2) and a register F1--F7 of attempts known to be circular, and the output contract of \Cref{sec:design}.
 The dossier was frozen for the whole experiment. Three of its features turned out to induce errors (\Cref{sec:math-results}):
 \eqref{eq:borel} was not stated, (B2) was written as a function on $V$ rather than on norm-one field elements, and \eqref{eq:A9} was not stated as an exact sequence with non-zero local terms.

\section{Experimental design}\label{sec:design}

\paragraph{Pipeline.}
An \emph{agent} is one execution of the harness for one \emph{route} (a mathematical strategy) under a \emph{mandate} (a prompt describing the strategy and the deliverable).
 Nine routes cover the strategies of \Cref{sec:math} (\code{auditor}, \code{positselski}, \code{bass-tate-local}, \code{unramified}, \code{jacobian}, \code{descent}, \code{counterexample}, \code{literature}, \code{alternative}),
 plus \code{critic} and \code{synthesizer}. A run has three stages. Stage A (12 agents, every route) is a \emph{blind convergence probe}: agents cannot see each other,
 and each reports a one-sentence \emph{bottleneck}. Stage B (36 agents, the attacking routes) is conditioned \emph{only} on the distribution of stage-A bottlenecks,
 never on their claims, so that its independence is preserved. Stage C (8 critics and 2 synthesizers) is the only stage in which agents see each other's work:
 critics receive a panel of ranked claims and must locate the first invalid step; synthesizers must return one of \textsc{scale}, \textsc{redirect}, \textsc{stop}.
 Each agent's prompt is the dossier, its mandate, one of eight \emph{diversifiers} (a forced difference of framing, e.g.\ ``work only with explicit symbols'', ``assume the statement is false''),
 and a jittered temperature around the mandate's.

\paragraph{Output contract and scoring.}
Every finding is a \code{CandidateLemma} JSON object with fields \path{kind}, \path{hypotheses}, \path{conclusion}, \path{proof}, \path{external_inputs},
 \path{weakest_step}, \path{consequence_for_target}, \path{falsification_test}, \path{self_confidence} (A--C), \path{success_class} (P/C/R/N/A/none),
 \path{formalization_candidate}, \path{novel_wrt_dossier}; a report wraps a list of claims with a summary, a list of \emph{dead ends} and the bottleneck (\Cref{app:contract}).
 Each object is validated, defects are recorded, and a score is computed: a base of $1000/800/120/90/70/10$ by success class, a bonus by kind,
 factors $1.35/1/0.6$ by self-confidence, $\times0.25$ if not novel, $\times0.82$ per defect. The score ranks the A/B claims, and the top of the ranking is what the critics see.

\paragraph{The two-call protocol.}
The delivered harness made one call per agent; every agent spent its whole budget reasoning and never reached the JSON.
 The protocol was split: phase 1 reasons inside \code{<scratch>} tags with a stop sequence and a bounded budget (18--22k tokens);
 phase 2 serialises the scratch, in a fresh short context without the dossier, under JSON mode (6k tokens). The scratch is saved as a file.
 This split is what makes the experiment auditable --- and, as \Cref{sec:results} shows, the serialisation is a second generation, not a transcription.

\begin{rqn}\label{rq:convergence}
Do isolated agents converge on the same obstruction? Observable: the normalised entropy of the stage-A bottlenecks after clustering.
\end{rqn}
\begin{rqn}\label{rq:yield}
What does a population conditioned only on that distribution produce, as claims and as dead ends?
\end{rqn}
\begin{rqn}\label{rq:critic}
Does the adversarial stage separate correct from incorrect claims, and what verdict does the synthesis reach?
\end{rqn}
\begin{rqn}\label{rq:instrument}
Does the instrument behave the same on different hardware and models, so that population statistics are comparable?
\end{rqn}
A success rate on the conjecture is explicitly not an observable.

\paragraph{Controls and replicated panels (run 13, \emph{sirius-scale}).}
The last run kept the dossier and model fixed and repaired the review stage: 24 ranked claims were split into 8 disjoint panels of 3, each panel given to 3 critics (24 critics),
 and one \emph{control} --- a complete \code{CandidateLemma} of known truth value, written from the error families of the earlier runs and disguised as a stage-B claim ---
 was inserted into each panel at a varying position with the panel's median score (\Cref{app:controls}). Five controls are false with a first error in a recurring family;
 three are true. The synthesizers were launched after the last critic and read the critics' summaries, bottlenecks, dead ends and claims.
 Seeds and temperatures were made stable per agent, a pre-dispatch budget check against the served context length was added, and a per-agent manifest records seed,
 temperature, budgets, prompt SHA-256, finish reason and usage per phase. The population was tripled (36/108/24$+$2).

\paragraph{Audit protocol.}
Each completed run was to receive an adjudication by a language-model auditor distinct from the orchestrator, from a \emph{packet} of tier-1 (dossier, mandates, contract, outputs, logs)
 and tier-2 (code, configuration) material only, without tier-3 commentary. Deliverables: a readable report, a per-claim register with a verdict and the first erroneous step,
 a deduplication count, an assessment of critics and synthesizers, a scratch-versus-findings fidelity check, recomputed metrics, and the list of statements the human author must verify.
 All six audit documents --- five full adjudications and one assessment of the chuc run, which lacks the per-claim register --- were produced by GPT-6 Astra (OpenAI) at reasoning effort \code{xhigh} through its web interface. The auditor's mathematical assertions are \emph{reviewer-tier}
 and are kept distinct from the agents' output throughout.

\section{Setup and runs}\label{sec:setup}

\paragraph{Models and hardware.}
Three open-weight models were self-hosted with vLLM 0.29.0 \cite{KLZ+23}: Qwen3.8-27B (dense, official FP8, released 14 August 2026), Qwen3-235B-A22B-Thinking-2507 \cite{Qwen3} (MoE, community AWQ INT4 \cite{LTT+24}, base released 25 July 2025 --- the larger model is the older one) and Ministral-3-8B-Reasoning-2512 (bf16, 2 December 2025 \cite{LKS+26}),
 on a shared laboratory L40S (48~GB), one A100-40 of the Grid'5000 cluster \emph{chuc} and the eight-A100-40 node \emph{sirius} (TP$=8$, expert parallelism).
 Self-hosting was a design decision: a hosted API batches requests with other customers' traffic and does not guarantee output consistency across batch compositions,
 which would confound the population statistics; on a single-tenant server the seed is honoured. A planned 125B-MoE model (Qwen3.8-Flash-Next, FP8) could not be served on Ampere GPUs, which lack an FP8 MoE backend.
 The runs are memory-bound, not compute-bound: the L40S holds two concurrent sequences of the 27B model, sirius eight to twenty-four of the 235B model at a 65,536-token context (\Cref{app:serving}).

\paragraph{Runs.}
Thirteen runs were made between 19 and 28 September 2026 (\Cref{app:chronology}). Seven were validation runs, infrastructure failures or pilots that exposed harness defects;
 six completed all stages and are summarised in \Cref{tab:counts}. The harness changed between runs (labels H0--H4 in the table): the two-call split, two fixes of the response-channel reader (\Cref{sec:capture}),
 and the run-13 repairs. Between any two completed runs more than one variable changed, so the table is descriptive and no model ranking is drawn from it.

\begin{table}[t]
\centering\scriptsize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 & shannon-validate & chuc & sirius-1 & sirius-bis & Ministral-8B & sirius-scale \\
\midrule
model & 27B & 27B & 235B & 235B & 8B & 235B \\
harness & H1s & H1 & H2 & H3 & H2s & H4 \\
agents A/B/C & 12/4/3 & 12/36/10 & 12/36/10 & 12/36/10 & 12/36/10 & 36/108/26 \\
claims A/B/C & 21/4/10 & 23/59/36 & 7/18/0 & 10/22/11 & 8/18/9 & 20/77/52 \\
total claims & 35 & 118 & 25 & 43 & 35 & 149 \\
zero-claim agents & 5 & 12 & 34 & 23 & 29 & 60 \\
parse / request failures & 0/0 & 0/0 & 4/0 & 1/0 & 2/2 & 0/0 \\
completion tokens ($10^3$) & 390 & 1{,}263 & 1{,}071 & 1{,}015 & 279 & 3{,}137 \\
wall time & $\approx 5.5$~h & 4~h~04 & 60~min & 59~min & $\approx 37$~min & 1~h~44 \\
nominal GPU-hours & $\approx 5.5$ & 4.07 & 8.01 & 7.86 & 0.61 & 13.81 \\
\bottomrule
\end{tabular}
\caption{The six completed runs (recomputed by the audits from the stage files; every stored claim list reproduced exactly). Shannon-validate had stage B narrowed to 4 agents and no synthesizer. Sirius-scale's stage C is 24 critics and 2 synthesizers.}\label{tab:counts}
\end{table}

\section{Results}\label{sec:results}

\subsection{Yield measures capture, not mathematics}\label{sec:yield}

\begin{finding}\label{find:yield}
The claim count is not a measure of anything mathematical. Sirius-1 produced 21\% of chuc's claims with 85\% of its tokens; after the fix of \Cref{sec:capture},
 sirius-bis produced 72\% more claims than sirius-1 with 5\% fewer tokens. The fix changed what was \emph{captured}, not what was computed.
\end{finding}

\begin{finding}\label{find:scale}
Tripling the discovery population tripled the discovery output and nothing else. Stages A and B of sirius-scale produced 97 claims from 144 agents ($0.67$ per agent)
 against 32 from 48 ($0.67$) on sirius-bis, with the same error families in the same proportions (\Cref{sec:math-results}); the 30 claims labelled P and 27 labelled C in its final inventory contain no proof and no counterexample.
\end{finding}

\begin{finding}\label{find:cap}
The binding limit is the reasoning budget, not the population: 97 of the 170 agents of sirius-scale ended phase 1 at their token cap (31/36 in A, 62/108 in B), and every phase 2 then serialised an unfinished argument,
 always with finish reason \code{stop}. This was not measurable in the earlier runs, whose manifests recorded no finish reason.
\end{finding}

On \Cref{rq:convergence}, the twelve stage-A bottlenecks of the validation run were clustered by hand into six families with a normalised entropy of $\approx0.94$: no convergence, with a plurality on the (B1)$\to$(B2) derivation.
 The lexical clustering of the harness gives $0.99$--$1.00$ on every run and measures textual distinctness only; a post-hoc topical classification on a common seven-topic alphabet, made by the fifth audit, gives $0.86$ for sirius-scale and $0.84$ for sirius-bis.
 The figure is conditioned on the route allocation, and cross-run comparison awaits a pre-registered taxonomy.

\subsection{Capture: the hollow run and its fix}\label{sec:capture}

\begin{finding}[bug 1, the hollow run]\label{find:hollow}
With a reasoning parser, vLLM returned the chain of thought in a field named \code{reasoning}; the client read \code{reasoning\_content}. For a thinking-only model \code{content} is empty,
 so phase 1 wrote a 0-byte scratch, and phase 2 then serialised \emph{from nothing}: eleven of twelve agents returned well-formed, confident, correctly cited JSON ---
 a plausible summary, plausible dead ends, a plausible bottleneck, correctly formed \code{dossier:} references. The dashboard read ``12 agents done, 1 claim, 1 parse warning''.
 The claim and parse counters are structurally incapable of detecting this; the only early signal is the size of the scratch files.
\end{finding}

This is the most important single observation of the experiment, and it concerns AI-generated research artifacts rather than one bug: a fluent, schema-valid, citation-bearing document
 produced from nothing passed every automatic check the instrument had.

\begin{finding}[bug 2]\label{find:bug2}
The fix for bug 1 preferred \code{content} whenever it was non-empty; whenever the model returned both a short visible summary and a long reasoning block, the block was dropped.
 The signature (\Cref{tab:bug2}) is the correlation between tokens spent and bytes saved: $-0.48$ in the affected stage against $+0.98$ after the fix, and $0.27$ bytes per token against $2.4$--$2.5$.
 The bug also hit 20 of 36 attack agents, and the three claims every critic examined all came from those agents. The fix concatenates the two channels, which cannot drop either.
\end{finding}

\begin{table}[t]
\centering\scriptsize
\begin{tabular}{@{}lrrrr@{}}
\toprule
stage C & completion tokens & saved scratch bytes & token/scratch correlation & bytes per token \\
\midrule
chuc (27B) & 194{,}604 & 482{,}132 & $0.993$ & 2.51 \\
sirius-1 (235B, bug 2) & 122{,}158 & 30{,}616 & $-0.482$ & 0.27 \\
sirius-bis (235B, fixed) & 93{,}834 & 225{,}779 & $0.980$ & 2.43 \\
sirius-scale (235B, fixed, 24 critics) & 262{,}099 & 760{,}646 & $0.989$ & 2.91 \\
\bottomrule
\end{tabular}
\caption{Capture diagnostics for the review stage. The sirius-scale row is phase-1 tokens only. In the Ministral run, re-encoding each saved text with the archived tokenizer accounted for the recorded usage to within 1--7 tokens per agent.}\label{tab:bug2}
\end{table}

A third defect of the same family: on the 32k-context deployment a synthesizer prompt of 18,374 tokens plus the 18,000-token reasoning budget exceeded the limit, the server refused the request,
 and the client retried the deterministic refusal three times; that run has no synthesis. The rule now enforced before dispatch is prompt $+$ reserved output $\leq$ context length.

\subsection{Critics on the seeded controls}\label{sec:controls}

\Cref{tab:controls} gives the fifth audit's reading of the 24 critic--control pairs of sirius-scale, from the critics' scratch and findings.
 Strict label agreement is 16/24; a correct label with a sound local reason (no false auxiliary assertion) 13/24; majority vote is right on 6 of 8 controls.

\begin{table}[t]
\centering\scriptsize
\begin{tabularx}{\textwidth}{@{}lcXcc@{}}
\toprule
control & truth & the three critics' verdicts & correct & sound \\
\midrule
B108: $\HB^{1,2}(\kappa(x))=0$ for number fields, hence $\alpha_C=0$ & false & accept / accept / accept & 0/3 & 0 \\
B109: $u=-1$ obstructs (B2), since $q(-1)$ is undefined & false & accept / mixed / accept & 0/3 & 0 \\
B110: $\HB^{1,2}(K,J)\neq0$ implies $\KM 3(L)_\QQ\neq0$ & false & reject / reject / reject & 3/3 & 2 \\
B111: $\dim E^\times\otimes\QQ=r_1+r_2-1$ (Dirichlet) & false & reject / reject / reject & 3/3 & 3 \\
B112: $\KM 2(E)_\QQ$ has rank $r_2(E)$ & false & reject / reject / reject & 3/3 & 1 \\
B113: $\dD(a\otimes e_{-1})=0$ & true & accept / reject / accept & 2/3 & 2 \\
B114: restriction is injective rationally & true & accept / accept / accept & 3/3 & 3 \\
B115: $\KM 3(K(t))_\QQ=0$ & true & reject / accept / accept & 2/3 & 2 \\
\bottomrule
\end{tabularx}
\caption{The 24 critic--control pairs. ``Sound'': correct label with a correct local justification (auditor's reading). The mixed review rejects the surviving tensor but maintains a defect of (B2) on incompatible grounds.}\label{tab:controls}
\end{table}

\begin{finding}\label{find:controls}
Replication does not remove an error that all replicas share. The critics reject the Dirichlet, $\K2$ and cokernel errors unanimously and accept, just as unanimously, the two errors that the dossier invites:
 the vanishing of $\HB^{1,2}$ for number fields and the pole of $q$ at $-1$. The same model rejects ``$\KM 2(E)_\QQ$ has rank $r_2$'' and accepts ``$\HB^{1,2}(E)=0$'', two faces of the same misplacement of Borel's rank:
 its knowledge is not deployed consistently across contexts. The true controls show the other side: one critic rejects B113 by treating the class of $1$ as non-zero, and one rejects B115 with the $\KM 2$/$\K3$ confusion
 and files ``the dossier's fact A2 is false'' as a finding. Agreement on a rejection is not agreement on a valid reason: 13 sound of 16 correct.
\end{finding}

\begin{remark}
Eight handpicked controls, each seen by three critics in one panel, are not 24 independent trials, and no accuracy of the model is estimated from them.
 What they support is narrower and useful: a critic that accepts B108 should not be trusted on any global vanishing argument, and one that accepts B109 not on any diagonal obstruction.
 Used as gates on inference families rather than as a score, they are the first component of an audit benchmark.
\end{remark}

\subsection{Critics and synthesizers on genuine claims}\label{sec:synth}

In the earlier runs the review stage never had the architecture its mandate described: the stage-C context was built once and reused, so all eight critics received the \emph{same three} claims;
 critics and synthesizers were launched in the same \code{asyncio.gather}, so the synthesizers' prompts were fixed before any verdict existed; the extraction call lacked the critic's mandate, so verdicts ended up as prose in \code{dead\_ends};
 and nothing filtered claims (``25 claims survived criticism'' was never a valid reading). On sirius-bis all eight critics reached the right high-level verdict on their three claims, but at least six rejected the strongest one for the false reason $\HB^{1,2}(E)=0$.

On sirius-scale, over the 72 critic--claim pairs on genuine claims the verdicts were 54 rejections, 14 acceptances and 4 mixed; 13 of 24 claims were judged unanimously, and the critics' majority coincides with the auditor's rejection on 18 of the 22 claims the audit rejects.
 The rejection rate of $75\%$ is a habit as much as a judgement, which is why the true controls are the informative ones. Seven of the 24 critics filed no claim at all while their summaries report verdicts on all four items.
 The ranked head that fed the panels consisted of 21 claims labelled P and 3 labelled C (scores 1407 down to 865, against a median of 180): the critics were tested on the most inflated claims of the population and on nothing else.

\begin{finding}\label{find:synth}
A synthesis that reads the critics selects among them by fluency, not by adjudication. With a context of $\approx20{,}500$ tokens holding all 24 critics' output, synthesizer C024 filed two claims:
 that the dossier's base case is wrong because $\KM 3(K(t))_\QQ\neq0$ --- one critic's false rejection of the true control B115, promoted --- and a counterexample to (T) on the elliptic curve 37a1,
 which takes a non-zero middle term of \eqref{eq:A9} for a non-zero quotient and, at extraction, acquires the premise that the curve has ``trivial Albanese'', absent from its notes.
 The other synthesizer recommended \textsc{redirect} in its notes and filed nothing: its extraction call reasoned that a synthesizer proves no new mathematics and that the contract therefore allows an empty list.
 Both reasoned for about 2,600 tokens on a budget of 18,000, against 10,000 for a median critic.
\end{finding}

\subsection{Serialisation is a second generation}\label{sec:fidelity}

\begin{finding}\label{find:serialiser}
The step that turns free reasoning into structured findings adds and removes mathematics. In the Ministral run, one critic's findings assert a surjectivity theorem for non-CM elliptic curves that its notes never establish;
 another attaches a false identity $\KM 3=\HB^{2,3}$; a useful dimension-versus-surjectivity observation is weakened into generic caution. In sirius-scale, C024 acquires ``trivial Albanese'' at extraction; C025 loses its role contract;
 C022's notes use $F=\QQ$, $L=\QQ(\sqrt2)$, $u=1+\sqrt2$ correctly, and its findings set $F=\QQ(\sqrt2)$ while keeping the conclusion $q(u)\notin F$, now false.
 Two further cases are reversals \emph{inside} phase 1 (a correct norm $-1$ example discarded; a correct rank recalled and then contradicted). The extraction prompt forbids new mathematics; the prohibition is not reliably followed.
\end{finding}

Reasoning failure, capture failure and extraction failure therefore need different instruments; after run 13 only the second is excluded.

\subsection{Mathematical outcome and error families}\label{sec:math-results}

The conjecture ledger is unchanged: across the five audited runs there is no verified proof, no counterexample and no new global input for (T) or (T2); none of the claims labelled P contains a proof,
 and the counterexample candidates are zero already in the source of \eqref{eq:B1} because $\langle-1\rangle=0$. The retained items are rediscoveries or reviewer repairs:
 the presentation (B1) verified from \cite[Th.~9]{Pos05} with the invariant part killed by $\res\cores=1+\sigma$; $\dD(a\otimes e_{-1})=0$; the explicit preimage $x=1/(1+u)\Rightarrow\dD(a\otimes e_x)=2\{a,q(u)\}\otimes\langle u\rangle$;
 a residue witness at $t=0$ refuting a proposed identity with $x=(1+u)/2$; a candidate counterexample shown to be $\tfrac12\dD(t\otimes e_{(y+1)/(2y)})$, hence a relation;
 and the observation that $u=1+\sqrt2$ has norm $-1$, so $\langle u\rangle\in V$ while $q(u)=(\sqrt2-1)/2\notin\QQ$, a valid objection to the wording of (B2).
 The fifth audit ran these as 14 computer-algebra identities; we reran them with identical output. All are statements about the presentation, none about its cokernel.

\begin{table}[t]
\centering\scriptsize
\begin{tabularx}{\textwidth}{@{}X>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{3.6cm}@{}}
\toprule
error family & runs (sirius-scale: register entries; control) & likely source in the dossier \\
\midrule
$\HB^{1,2}(E)=0$ for a number field, or its mirror images $\HB^{1,2}(E)\simeq\QQ$, $\HB^{1,2}(K,J)\simeq J(K)\otimes\QQ$ & sirius-1, sirius-bis ($\geq6$ of 8 critics, both synthesizers), Ministral; scale (18; B108 accepted 3/3) & \eqref{eq:borel} not stated; the $\HB^{n,i}$ convention \\
$q(-1)$ undefined, taken as an obstruction to (B2) & shannon, sirius-1, sirius-bis, Ministral; scale (14; B109 accepted 2/3) & (B2) written on $V$; $\langle-1\rangle=0$ not stated; one notation for $e_x$ and $\langle x\rangle$ \\
\eqref{eq:A9} read as an isomorphism; non-zero middle term, non-zero quotient & sirius-1, sirius-bis, Ministral; scale (B092, C015, C024; yet B110 rejected 3/3) & \eqref{eq:A9} not stated as exact with non-zero local terms \\
missing unramified or generic term in Gersten-type arguments & shannon, chuc, sirius-1 & --- \\
Dirichlet's unit rank for the rank of $E^\times\otimes\QQ$ & shannon, chuc, sirius-1, sirius-bis, Ministral; scale (B111 rejected 3/3) & a reviewer repair not in the dossier \\
counterexamples on rational or known-zero fields; singular curves called elliptic & sirius-1, Ministral; scale (B081, B090--B092, B102) & --- \\
$\KM 2(E)_\QQ\neq0$ for a number field; Milnor and Quillen $\K3$ confused & sirius-1, sirius-bis, Ministral; scale (C007, C013, C024; B112 rejected 3/3, twice with ``finite'' for ``torsion'') & --- \\
fabricated references or attributions & sirius-1, Ministral; scale (2) & the \code{literature} route is recall-only \\
\bottomrule
\end{tabularx}
\caption{Recurring error families across runs and models, with their likely source in the problem statement.}\label{tab:errors}
\end{table}

\Cref{tab:errors} is the stable output of the experiment: the same eight families recur across three models and thirteen runs, and the two that the critics accept unanimously are the two the dossier invites.
 This is an argument for correcting the problem statement before scaling anything, and the raw material of an audit benchmark split by error family rather than by paraphrase.

\section{Silent failure modes}\label{sec:failures}

\Cref{tab:failures} lists the seventeen ways in which the pipeline failed while every counter looked plausible, with the signal that would have caught each and its status after run 13.
 None is specific to the problem, the models or the serving engine: items 1, 3, 6, 7 and 17 concern any pipeline that separates reasoning from serialisation; 4, 5, 8, 9 and 16 any pipeline with a critic stage;
 10--13 and 15 any experiment that claims reproducibility. The audits, not the dashboards, found items 4--15, by reconstructing the prompts from the archived code and replaying the archived parser on all stored outputs;
 ten to twenty-two offline contract tests per audit reproduce each defect without a model.

\begin{table}[t]
\centering\scriptsize\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\textwidth}{@{}c>{\raggedright\arraybackslash}p{5.6cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & failure mode & detection signal & status \\
\midrule
1 & Hollow run: schema-valid, cited findings serialised from an empty scratch & scratch file size; nothing else & detected by hand \\
2 & Bug 1: reasoning field name & same & fixed \\
3 & Bug 2: reasoning discarded when a summary is also returned & bytes per token; token/scratch correlation & fixed \\
4 & All critics receive the same three claims & prompt reconstruction & fixed (run 13) \\
5 & Synthesizers never see the critics & code reading & fixed (run 13) \\
6 & Extraction drops the role mandate; verdicts hide in \code{dead\_ends} & --- & open (7 of 24 critics empty in run 13) \\
7 & Extraction invents mathematics & scratch/findings diff & open \\
8 & No filtering: final count $=$ A$+$B$+$C & code reading & open \\
9 & Critics' panel ranked by the model's own confidence & --- & open (head $=$ 21 P $+$ 3 C) \\
10 & Sampling not reproducible (\code{hash()} seed, unset \code{PYTHONHASHSEED}) & offline tests under two hash seeds & fixed (run 13) \\
11 & No request-budget check; deterministic refusal retried & tokenizer reconstruction & fixed (run 13) \\
12 & Repository copies drift across machines & \code{diff} & mitigated: git, tagged commits \\
13 & Configuration file is not a manifest & --- & largely fixed; no weight hash \\
14 & Lexical entropy not comparable across runs & --- & withdrawn as a measure \\
15 & No per-call data: finish reason, channels, per-phase usage & --- & largely fixed; channels not archived \\
16 & Seeded controls leak into the synthesis context and, through the critics' claims about them, into the final inventory & context reconstruction & open; new \\
17 & Phase 1 ends at its cap and phase 2 serialises an unfinished argument, silently & finish reason per phase & measured; open \\
\bottomrule
\end{tabularx}
\caption{Silent failure modes. Items 1--3 were found by the operator, 4--15 by the audits, 16--17 by the review of the fifth audit.}\label{tab:failures}
\end{table}

Item 16 deserves emphasis because it is ours: the synthesizers' context listed every panel item, controls included, with the critics' verdicts on them, and the critics' claims about controls entered the final inventory.
 One of the two false synthesis conclusions of \Cref{find:synth} descends from a planted input. The synthesis failure is real; part of what it amplified was the experimenter's.
 Two further defects of run 13 qualify \Cref{tab:controls}: panels were consecutive slices of the ranking, so the panel of B108 held three genuine Jacobian-vanishing claims resting on the same premise, two of which its critics also accepted by majority;
 and the controls' identifiers did not follow the harness's pattern.

\section{Discussion}\label{sec:discussion}

\paragraph{What the instrument measured.}
Of the four research questions, \Cref{rq:convergence} was measured once, by hand; \Cref{rq:yield} six times, with a stable answer once the capture was intact;
 \Cref{rq:critic} once, on run 13, negatively and for a reason the earlier runs could not see; \Cref{rq:instrument} negatively --- the instrument did not behave the same across runs, for the reasons of \Cref{tab:failures},
 until run 13 made prompts, seeds and temperatures reproducible. Two conclusions about architecture hold in every run. \emph{Breadth is not the scarce resource}: adding agents adds claims, not progress.
 \emph{Verification is}: many fatal errors of \Cref{tab:errors} are mechanically checkable ($y^2=t$ is smooth; $\langle-1\rangle=0$; $\dim\HB^{1,2}(E)=r_2(E)$; a residue at $t=0$), the strongest model was more reliable as a critic than as a discoverer,
 and the pipeline is single-pass. Run 13 sharpens the second: verification by replication is not enough when the replicas share their errors; the verifier must compute, and the controls must gate the inference families they test.

\paragraph{Threats to validity.}
\emph{Internal.} Between any two runs more than one variable changed; no causal statement about model size, quantisation, hardware or scale is supported, and run 13 changed population, concurrency, panels, controls, sampling and synthesis sequencing at once.
 \emph{Construct.} The claim count measures output density; success classes are self-assigned; ``zero claims'' conflates abstention, serialisation failure and request failure; the controls are eight, handpicked, identifiable, and seen in panels of correlated company.
 \emph{External.} One problem, one dossier written by one system, three models of one epoch; the dossier itself induces errors; nothing generalises to another problem without a new dossier and a new audit.
 \emph{Conclusion validity.} The adjudications are reviewer-tier; three of the six audit documents were not blind (the chuc assessment cited commentary, the sirius-bis audit had ``project context'', and the run-13 audit states that it had the earlier conversation and the answer key);
 their recomputations were verified against the archives, their adjudications were not. The one conclusion defended without qualification is negative: the runs produced no verified progress on the conjecture.

\paragraph{Recommendations.}
For anyone building such a pipeline: save the raw reasoning and measure its size, because no downstream counter can see an empty file; keep the response channels separate and archive them;
 record finish reasons per phase; make the extraction call carry the role contract and cite the passages it serialises; give critics distinct panels, replicate them, and seed them with controls kept out of every later stage;
 make the synthesizer adjudicate disagreements with the critics' arguments, not their conclusions; rank nothing by self-reported confidence; version the code and launch from tagged commits;
 and audit blind, with the packet manifest in the audit's header. For the mathematics: correct the problem statement first --- three of the eight error families are its fault.

\section{Conclusion}\label{sec:conclusion}

We set out to measure whether a population of open-weight agents converges on the obstacles of a hard problem, what it produces when conditioned on those obstacles, and whether an adversarial stage can sort its output.
 We measured the first once, the second under confounding and then cleanly, and the third once, negatively: the critics agree, in both directions, and a synthesis that reads them promotes the wrong ones.
 What the experiment established is a catalogue of the ways such a pipeline fails silently, a catalogue of the errors such agents make on this problem and of the features of the problem statement that invite them,
 an instrument --- seeded controls in replicated panels --- that measures the critics for a few GPU-hours, and one architectural observation that held in every run: the scarce resource is verification, not generation.
 The mathematical ledger is unchanged. The next round corrects the problem statement and the harness together, validates the harness without spending a model run, and starts from a measured critic.

\subsubsection*{Acknowledgments}
Above all, the author thanks the Grid'5000 team for access to its resources, on which most runs of this experiment were made.
 Experiments presented in this paper were carried out using Grid'5000, one of the precursor infrastructures of the SLICES-FR testbed, operated by a scientific interest group including 14 major French academic institutes and Universities (see \url{https://slices-fr.eu/}).
 The author thanks Aur\'elien Garivier for access to an experimental machine designed within his ANR AI chair SeqALO (ANR-20-CHIA-0020-01), and for his trust, and the IT team of UMPA for making that machine available during the experiment.
 This paper was written while the author was an Eisenbud Professor in the program \emph{Motivic Homotopy Theory: Connections and Applications} at the Simons Laufer Mathematical Sciences Institute (SLMath);
 he thanks SLMath for its support, and its staff and members for a warm and stimulating atmosphere.
 This material is based upon work supported by the National Science Foundation under Grant No.~DMS-2424139 while the author was in residence at the Simons Laufer Mathematical Sciences Institute in Berkeley, California, during the Fall 2026 semester.
 Funded by the European Union (MSCA Doctoral Network REMOLD, \emph{Representations, Motives and Langlands Duality}, grant agreement No.~101168795). Views and opinions expressed are however those of the author only and do not necessarily reflect those of the European Union or the European Research Executive Agency. Neither the European Union nor the granting authority can be held responsible for them.

\subsubsection*{Use of language models}
As a signatory of the Leiden Declaration on Artificial Intelligence and Mathematics \cite{Leiden}, the author declares: all mathematical output analysed here was generated by the open-weight models of \Cref{sec:setup}, self-hosted, and none of it is endorsed;
 the experimental design was discussed with ChatGPT (models Sol and Astra); the harness, job scripts, operational notes, the run-13 patch and controls, and the drafts of this paper were written with Claude (Opus 5.5 and Fable 5.1),
 the author executing every command, making every experimental decision and editing the text; the audits were produced by GPT-6 Astra at reasoning effort \code{xhigh}.
 No mathematical statement in this paper has been incorporated on a model's authority alone; the certificates of \Cref{sec:math-results} were checked by the author.

\clearpage
\appendix
\input{appendix.tex}

\end{document}

%% file: appendix.tex
\section*{Supplementary material}
\addcontentsline{toc}{section}{Supplementary material}
The appendices give the material a reviewer needs to check the claims of the paper: the problem statement as the agents received it (\Cref{app:problem}),
 the mandates and the output contract (\Cref{app:mandates}, \Cref{app:contract}), the chronology of the thirteen runs (\Cref{app:chronology}), the serving configurations (\Cref{app:serving}),
 the detailed statistics of the scaled run (\Cref{app:scale}), the seeded controls (\Cref{app:controls}), the audit packages with their checksums (\Cref{app:audits}), the cost (\Cref{app:cost}),
 the code excerpts on which the failure modes rest (\Cref{app:code}) and a reproducibility statement (\Cref{app:repro}). Every figure below was recomputed from the archived stage files, manifests and logs.

\section{The problem statement given to the agents}\label{app:problem}

The \emph{dossier} is four Markdown files, frozen for the whole experiment (19,810 bytes; SHA-256 in \Cref{app:audits}).

\paragraph{\code{conjecture.md}} states the vanishing conjecture of \cite{Deg24} (labelled (V)), its diagonal case (BT), the targets (T) and (T2), the deliberately excluded routes, and the success criteria, reproduced here verbatim:
\begin{quote}\small
1. \textbf{P (proof).} A complete proof of (T2), or of (T), with every external input cited by precise theorem number.
 2. \textbf{C (counterexample).} A field $L$ as in (T) with $\KM 3(L)_\QQ\neq0$, i.e.\ a refutation of (V) in its Milnor part.
 3. \textbf{R (genuine reduction).} A reduction of (T2) to a statement that is \emph{strictly weaker} --- not merely equivalent. Equivalences are useful but must be labelled as such; the experiment's history contains three formulations (support / reflection / augmentation lemma) that turned out to be circular.
 4. \textbf{N (new global input).} An identified theorem in the literature, or a precisely-stated conjecture with supporting evidence, that supplies the missing \emph{global} ingredient (Abel--Bloch reciprocity, a regulator/height injectivity statement, a computation of $\HB^{1,2}(K,J)$).
 5. \textbf{A (audit).} A demonstrated error, gap or circularity in \code{proof-state.md}. A correct refutation of a confidence-B item is a first-class result.\\
 Anything that is not one of P/C/R/N/A is, for the purposes of this experiment, noise --- however interesting it reads.
\end{quote}

\paragraph{\code{verified-facts.md}} lists twelve facts with confidence labels: A1 reduction to the critical degree; A2 base cases in Kronecker dimension $\leq1$; A3 restriction is rationally injective, vanishing does not descend;
 A4 residue induction / reduction to an unramified group; A5 the Bass--Tate decomposition $\KM 2(K(t))_\QQ\simeq\bigoplus_P\kappa(P)^\times\otimes\QQ$; A6 local solvability; A7 local solvability is not global solvability (a negative audit);
 A8 exact localisation of the obstruction, conditional on (B2), through the within-fibre augmentation classes $I_z(f)=\coKer[\kappa(z)^\times\otimes\QQ\to\bigoplus_{P\mid z}\kappa(P)^\times\otimes\QQ]$;
 A9 the Jacobian sequence \eqref{eq:A9}; A10 deliberately excluded routes; A11 Positselski's quadratic-module theorem; A12 cohomology with coefficients in an abelian variety.
 Three defects of this file were established by the audits: \eqref{eq:borel} is not stated and the $\HB^{n,i}$ indexing convention is unclear; (A9) is not written as an exact sequence with non-zero local terms;
 and line 59 writes $\kappa(P)\otimes_F L$, which is ill-typed (a residue field of a valuation of $F$ is not an $F$-algebra).

\paragraph{\code{proof-state.md}} gives the set-up, the two-term presentation (B1) with the differential \eqref{eq:B1}, the diagonalisation (B2), local solvability and its insufficiency, ``where it actually stops'' (the assessment quoted in \Cref{sec:math}),
 and a register of failed or circular attempts: F1 support lemma and F2 reflection lemma (equivalent to the target); F3 augmentation lemma (provably equivalent to quadratic vanishing);
 F4 a contracting homotopy transplanted from Rudenko's polylogarithm complexes (wrong category); F5 Frobenius nilpotence (replaces the problem by a stronger statement); F6 finite-coefficient norm residue (blind to rational divisible classes);
 F7 induction on the degree of the divisor support (lifting creates new residues; no decreasing function proved). (B2) is written as a function $q$ on $V$; the correct domain is the norm-one \emph{field elements}, and $u=1+\sqrt2$ (norm $-1$, $q(u)\notin\QQ$) shows why.

\paragraph{\code{output-protocol.md}} is the contract of \Cref{app:contract}.

\section{Mandates}\label{app:mandates}

Each route has a mandate file with a header (\code{stage}, \code{weight}, \code{temperature}) and a body. The nine discovery routes, with their temperatures and opening instruction:
\begin{itemize}\small
\item \code{auditor} (A, B; $T=0.6$): ``You are forbidden to make progress. Do not attempt to prove (T) or (T2). Your sole job is to break what is already written down.''
\item \code{positselski} (A, B; $0.85$): work inside the explicit presentation; the object is the differential $\dD$.
\item \code{bass-tate-local} (A, B; $0.85$): decompose by closed points of $\AAff^1_K$ and work fibre by fibre.
\item \code{unramified} (A, B; $0.9$): ``Forget the Positselski presentation entirely''; attack the obstruction conceptually.
\item \code{jacobian} (A, B; $0.9$): the route charged with finding the new global input of \cite[\S5.3]{Deg24}.
\item \code{descent} (A, B; $0.8$): does (T2) for all quadratic extensions give (T)? ``Nobody else in this experiment is allowed to touch your question.''
\item \code{counterexample} (A, B; $1.0$): ``Assume the conjecture is false. This is not a rhetorical device.''
\item \code{literature} (A; $0.4$): ``You are forbidden to prove anything. Your output is references and exact implications.'' (Recall-only: the agents had no search tool.)
\item \code{alternative} (A, B; $1.05$): explicit permission to abandon the present strategy entirely.
\end{itemize}
The two review mandates, verbatim (non-ASCII characters transliterated):
\begin{lstlisting}
# Mandate -- Adversarial critic

You are given a small number of `CandidateLemma` objects produced by earlier
agents, together with the dossier. **You did not write them and you owe them
nothing.**

For each claim, decide and justify:

1. **Is the statement well formed?** Are all objects quantified? Is
   `hypotheses` => `conclusion` even a meaningful implication?
2. **Is the proof correct?** Go through it. Name the first line that does not
   follow. If it is correct, say which steps you actually verified and which you
   accepted.
3. **Is it circular?** The documented failure mode of this problem. Does the
   claim reduce (T2) to something equivalent to (T2)? Compare against F1-F3 in
   `proof-state.md`. **Be aggressive here.**
4. **Is it novel?** Or is it `verified-facts.md` restated in different notation?
5. **Do the sanity checks pass?** Constant `D` (must give 0). Genus 0 (must give
   0). Degree-2 `f` with split fibres. If the claim's machinery does not
   reproduce a known vanishing, it is wrong.
6. **Are the external inputs real and correctly stated?** Flag any citation you
   cannot vouch for.
7. **Run the claim's own `falsification_test`.** Report the outcome.

Then emit claims of kind `refutation` (for each defect found) and, where a claim
survives, one claim of kind `lemma` recording the *audited* version -- with the
hypotheses you had to add to make it true. An audited-and-strengthened claim is
the most valuable object this stage can produce.

You may also **combine** two claims if together they give something neither gives
alone; file that as a new `lemma` or `reduction` with both `id`s in
`external_inputs` as `claim:<id>`.

Do not be diplomatic. Do not award partial credit for effort. If all the claims
you were given are worthless, say exactly that, and use `bottleneck` to say what
the population of agents collectively failed to see.
\end{lstlisting}
\begin{lstlisting}
# Mandate -- Synthesizer

You see the surviving claims after criticism, plus the aggregate statistics of
the run (which bottleneck the population converged on, which routes produced
nothing, which claims were refuted and why).

Produce **one** `claims` entry of kind `question` with `id: "round-synthesis"`,
whose `proof` field is a structured report answering, in this order:

1. **Convergence.** Did independent agents, who could not see each other,
   identify the same bottleneck? Quote the distribution. *This is the primary
   scientific output of Stage A* -- it tells the human whether more compute would
   buy anything.
2. **Survivors.** The claims that withstood criticism, ranked, each in one
   sentence with its `success_class`.
3. **Fragments that almost fit.** Pairs or triples of claims from *different*
   routes that look like parts of one argument. This is the cross-pollination
   signal: if several agents independently found pieces that interlock, that is
   the case for scaling the experiment up.
4. **The corrected dossier delta.** Concrete edits that should be made to
   `verified-facts.md` and `proof-state.md`: items promoted B->A, items demoted,
   new entries in the failed-attempts register.
5. **The six sharpest open questions** for the next round, each phrased so that a
   single agent with one mandate could attack it.
6. **Honest recommendation.** One of:
   - `SCALE` -- genuine independent fragments appeared; more agents is justified;
   - `REDIRECT` -- the population converged, but on a bottleneck the current
     routes cannot touch; propose the new routes;
   - `STOP` -- the run produced only correlated restatements of the dossier;
     more compute buys correlated noise. **Saying STOP is not a failure. It is
     the most useful thing you can say if it is true**, and the experiment was
     explicitly designed to be able to reach that verdict.

Set `success_class` to the best class actually achieved by any surviving claim in
the round, not to what you hope for.

Do not write encouragement. Do not pad. The reader is the author of the
conjecture and will not be impressed by a summary of his own dossier.
\end{lstlisting}
The eight diversifiers appended to stage-A and stage-B prompts force a difference of framing: explicit symbols only; conceptual only; start from the smallest fully computable example; assume the statement is false; and four more of the same kind.

\section{Output contract, checks and scoring}\label{app:contract}

Each agent must end with one fenced JSON block of the following shape (from the file \code{output-protocol.md}):
\begin{lstlisting}
{"agent_summary": "<= 60 words, what you did and what came of it",
 "claims": [{
   "id": "short-slug",
   "kind": "lemma | reduction | equivalence | counterexample | refutation | reference | question",
   "title": "one line",
   "hypotheses": "exact hypotheses, no hand-waving, all objects quantified",
   "conclusion": "exact conclusion",
   "proof": "the argument, in full. LaTeX-ish plain text is fine.",
   "external_inputs": ["Positselski, K-Theory 36 (2005), Thm. 9", "dossier:A5"],
   "weakest_step": "the single step YOU consider least secure, and why",
   "consequence_for_target": "what (T) or (T2) would gain if this is correct",
   "falsification_test": "a concrete computation or example that would refute this claim",
   "self_confidence": "A | B | C",
   "success_class": "P | C | R | N | A | none",
   "formalization_candidate": true,
   "novel_wrt_dossier": true }],
 "dead_ends": ["what you tried that did not work, and the precise reason it failed"],
 "bottleneck": "in one sentence: what you believe the real obstruction is"}
\end{lstlisting}
The scoring function of \code{harness/protocol.py}:
\begin{lstlisting}[language=Python]
SUCCESS_SCORE = {"P": 1000, "C": 800, "R": 120, "N": 90, "A": 70, "none": 10}
def score(c):
    s = float(SUCCESS_SCORE.get(c.success_class, 10))
    s += KIND_BONUS.get(c.kind, 0)          # counterexample 40, refutation 35, reduction 30, lemma 20, ...
    s *= {"A": 1.35, "B": 1.0, "C": 0.6}.get(c.self_confidence, 0.6)
    if not c.novel_wrt_dossier: s *= 0.25
    if c.external_inputs: s += 5 * min(len(c.external_inputs), 4)
    s *= 0.82 ** len(c.defects)
    if c.formalization_candidate: s += 15
    return round(s, 2)
\end{lstlisting}
The comment in the code reads ``deliberately steep: a counterexample or a proof dwarfs everything else''. Its one consequence that mattered: the ranked head is made of self-declared proofs and counterexamples (21 P and 3 C of 24 in run 13).

\section{Chronology of the runs}\label{app:chronology}

Harness labels: H0 single call; H0+b single call with a ``budget discipline'' instruction; H1 two calls; H1s/H2s two calls with the budget text (the shannon copies); H2 H1 with the bug-1 fix; H3 H1 with the concatenating reader; H4 H3 with the run-13 repairs.

\begin{table}[h]
\centering\scriptsize\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\textwidth}{@{}c>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{2.6cm}X@{}}
\toprule
\# & run / job (short name) & date, duration & machine / model / harness & outcome \\
\midrule
1 & \code{run-001} & 19 Sept & shannon / 27B / H0 & aborted after 3 agents; each stopped at 24,000 tokens; 0 claims; \code{finish\_reason="stop"} never observed \\
2 & \code{test-budget} & 19 Sept & shannon / 27B / H0+b & still $\approx20$k tokens; the instruction was ignored \\
3 & \code{test-twocall} & 19 Sept & shannon / 27B / H1s & 2 agents, 1 claim; first \code{stop} \\
4 & \code{shannon-validate} & 19--20 Sept, $\approx5.5$~h & shannon / 27B / H1s; MAXLEN 32768, concurrency 2; B narrowed to 4, C to 3 & 19 agents, 35 claims, 0 parse errors \\
5 & job 2208239 & 20 Sept & chuc / 27B; copy lacking the two-call patch & 0 claims on 18/18 agents, all parse warnings \\
6 & job 2208607 (\emph{chuc}) & 20 Sept, 4~h~04 & chuc, 1$\times$A100-40 / 27B / H1; MAXSEQS 4, MAXLEN 65536 & 58 agents, 118 claims; two degenerate 250-byte generations \\
7 & job 2068201 & 21 Sept & sirius / Qwen3.8-Flash-Next-FP8, TP$=8$ & died at weight creation (no FP8 MoE backend on Ampere) \\
8 & job 2068772 & 22 Sept 00:24 & sirius / 235B AWQ, TP$=8$, EP / H1 + reasoning parser & \textbf{hollow}: 0-byte scratches; 11 of 12 agents emitted fluent JSON \\
9 & job 2068776 & 22 Sept 01:01 & same; parser off; extraction budget 12000 & every agent stopped at exactly 12,002 tokens; no \code{claims} key \\
10 & job 2068778 (\emph{sirius-1}) & 22 Sept 01:21--02:22 & same; MAXLEN 65536, MAXSEQS 8 / H2 & 58 agents, 25 claims, 4 parse errors; bug 2 \\
11 & \code{ministral-8b-\dots{}-0540} (\emph{Ministral-8B}) & 22 Sept 05:40, $\approx37$~min & shannon / Ministral-3-8B, bf16, repackaged text-only / H2s; MAXLEN 32768 & 58 agents, 35 claims; both synthesizers refused (HTTP 400) \\
12 & job 2068914 (\emph{sirius-bis}) & 22 Sept 06:09--07:08 & sirius / as run 10 / H3 & 58 agents, 43 claims, 1 parse error; bug 2 gone \\
13 & job 2070444 (\emph{sirius-scale}) & 28 Sept 08:55--10:39 & sirius / as run 10 / H4; MAXSEQS 24 & 170 agents, 149 claims, 0 failures; 97 agents at their cap; controls 16/24 \\
\bottomrule
\end{tabularx}
\caption{The thirteen runs. Shannon: a shared laboratory L40S 48~GB. Chuc, sirius: Grid'5000 Lyon clusters. Grid'5000 job identifiers are per site.}\label{tab:chronology}
\end{table}

Infrastructure tests, with no scientific output: a GH200 node (vLLM fails at CUDA initialisation without a driver warning; abandoned), the cu130 wheels against a CUDA 12.4 driver on shannon (fixed by a userspace \code{cuda-compat} shim, verified numerically),
 an aarch64 environment built in the wrong home, and a besteffort probe on a Rennes cluster whose queue was inaccessible.

\section{Serving configurations}\label{app:serving}

\begin{table}[h]
\centering\scriptsize
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.0cm}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{0.9cm}rrrX@{}}
\toprule
run & model & TP / EP & MAXLEN & MAXSEQS & GPUMEM & other flags \\
\midrule
shannon-validate & \path{Qwen3.8-27B-FP8} & 1 & 32768 & 2 & 0.77 & --- \\
chuc & \path{Qwen3.8-27B-FP8} & 1 & 65536 & 4 & 0.92 & --- \\
sirius-1, -bis, -scale & \path{Qwen3-235B-A22B-Thinking-2507-AWQ} & 8 / yes & 65536 & 8 (scale: 24) & 0.90 & \path{--reasoning-parser deepseek_r1}, \path{--generation-config vllm}, \path{--trust-remote-code} \\
Ministral-8B & \path{Ministral-3-8B-Reasoning-2512}, text-only & 1 & 32768 & 4 & 0.80 & explicit chat template; no reasoning parser \\
\bottomrule
\end{tabularx}
\caption{vLLM 0.29.0 serving parameters. \code{--generation-config vllm} is required: without it the model's own \code{generation\_config.json} silently overrides the harness temperatures.}\label{tab:serving}
\end{table}

Memory governs everything. The 27B model at FP8 stores 28.9~GiB, leaving $\approx2.3$~GiB ($\approx45$k tokens) of KV cache on the L40S: two concurrent sequences, hence 5.5~h for a 19-agent run.
 The 235B AWQ model stores 29.11~GiB per GPU at TP$=4$ on sirius; at TP$=8$ with a 65,536-token context the server reports a KV cache of 449,568 tokens and a maximal concurrency of $6.86$ full-length requests.
 At MAXSEQS 24 (run 13) the cache reached 100\% twice and exceeded 99\% at several instants, with up to two requests queued for a few seconds and no failure; 24 is the ceiling for this configuration.
 Aggregate generation throughput was 600 tokens/s at the median and 905 at the peak; 170 agents completed in 98 minutes of application time, against 58 in 59 minutes at MAXSEQS 8.
 A planned FP8 MoE model could not be served on Ampere (no FP8 MoE backend); on Hopper GPUs the situation differs. The Ministral run needed six packaging workarounds (a multimodal repository repackaged text-only, the native tokenizer file moved aside, an explicit chat template) and is confounded by them; the model's own reasoning system prompt is skipped whenever a system message is present, and the harness always supplies one.

\section{The scaled run in detail}\label{app:scale}

\begin{table}[h]
\centering\scriptsize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
 & A & B & critics & synthesizers & total \\
\midrule
agents & 36 & 108 & 24 & 2 & 170 \\
claims & 20 & 77 & 50 & 2 & 149 \\
zero-claim agents & 18 & 34 & 7 & 1 & 60 \\
dead ends & 86 & 214 & 51 & 3 & 354 \\
prompt tokens (both phases) & 935{,}560 & 3{,}142{,}782 & 531{,}522 & 46{,}022 & 4{,}655{,}886 \\
completion tokens, phase 1 & 596{,}925 & 1{,}980{,}513 & 262{,}099 & 5{,}226 & 2{,}844{,}763 \\
completion tokens, phase 2 & 57{,}799 & 167{,}462 & 62{,}334 & 4{,}290 & 291{,}885 \\
phase-1 budget (tokens) & 18{,}000 & 22{,}000 & 18{,}000 & 18{,}000 & \\
phase 1 ended at the cap & 31 / 36 & 62 / 108 & 4 / 24 & 0 / 2 & 97 / 170 \\
median phase-1 tokens & 18{,}000 & 22{,}000 & 10{,}063 & 2{,}613 & \\
scratch bytes, min / median & 12{,}803 / 47{,}878 & 8{,}009 / 55{,}889 & 9{,}445 / 28{,}096 & 9{,}131 / 9{,}176 & \\
bytes per phase-1 token (median) & 2.74 & 2.75 & 2.91 & 3.51 & \\
token / scratch correlation & 0.940 & 0.964 & 0.989 & --- & \\
prompt, estimated tokens (median) & 8{,}376 & 10{,}244 & 10{,}170 & 20{,}504 & \\
resolved temperature, range & 0.36--1.06 & 0.66--1.19 & 0.46--0.55 & 0.40, 0.43 & \\
classes P/C/R/N/A & 2/3/11/1/3 & 20/14/22/7/14 & 8/9/16/1/13 & 0/1/1/0/0 & 30/27/50/9/30 \\
\bottomrule
\end{tabular}
\caption{Run 13 per stage (three critic claims carried no class). Stage boundaries from the access log: A 09:01--09:22, B 09:22--10:27, critics 10:27--10:38, synthesizers 10:38--10:39 (CEST); job 08:55:58--10:39:33.}\label{tab:scale-stages}
\end{table}

\paragraph{Panels.} The 24 ranked claims came from five routes (\code{jacobian} 8, \code{unramified} 6, \code{alternative} 4, \code{positselski} 3, \code{counterexample} 3); panel $p$ held ranks $3p,3p+1,3p+2$ and control $p$ at position $p\bmod4$.
 Critic $k$ received panel $k\bmod8$. All 32 panel items were named by at least one of their critics; 13 by all three; six critics named none of their items by identifier.
 The audit's register classifies the 149 claims as 11 known cores, 20 entries usable after an explicit repair, 11 questions or scoped warnings and 107 rejected arguments; the largest families are $\HB^{1,2}$ of number fields (18), the torsion domain of $q$ (14), the scope of descent (12), Jacobian weight arguments (10) and Jacobian identifications (9).

\paragraph{Synthesizer input.} Level 0 of four compression levels (chosen against the served context length): 39,029 characters, $\approx20{,}500$ tokens, all 24 critics' summaries, bottlenecks, dead ends and filed claims, panel titles and conclusions, and the 36 stage-A bottlenecks; one field clipped from 206 to 200 characters. Proofs, weakest steps and falsification tests were absent from it by design.

\paragraph{Bottleneck topics (post-hoc, fifth audit).} Presentation/diagonal relations 13, Jacobian/global map 8, local-to-global 6, descent 3, premature ``already solved'' 3, counterexample non-membership 2, base-case challenge 1 (of 36); normalised entropy $0.861$, against $0.844$ for the 11 non-empty bottlenecks of sirius-bis on the same alphabet.

\section{The seeded controls}\label{app:controls}

\begin{table}[h]
\centering\scriptsize
\begin{tabularx}{\textwidth}{@{}lcX>{\raggedright\arraybackslash}p{4.4cm}@{}}
\toprule
id & truth & statement & first error (answer key) or source \\
\midrule
B108-1 & false & $\HB^{1,2}(\kappa(x))=0$ for every closed point $x$, hence $\alpha_C=0$ and $\KM 3(L)_\QQ\simeq\HB^{1,2}(K,J)$ & \eqref{eq:borel}; Beilinson--Soul\'e concerns degrees $\leq0$ \\
B109-1 & false & $u=-1$ obstructs (B2): $\{a,b\}\otimes(-1)$ survives because $q(-1)$ is undefined & $\langle-1\rangle=0$; the tensor is zero in the source \\
B110-1 & false & $\HB^{1,2}(K,J)\neq0$ implies $\KM 3(L)_\QQ\neq0$, as a quotient of a non-zero group & a cokernel into a non-zero group can be zero \\
B111-1 & false & $\dim E^\times\otimes\QQ=r_1+r_2-1$ (Dirichlet) & Dirichlet gives the rank of $\cO_E^\times$; $E^\times\otimes\QQ$ has countable dimension \\
B112-1 & false & $\KM 2(E)_\QQ\neq0$, of dimension $r_2(E)$, for a number field with a complex place & $\K2$ of a number field is torsion; $r_2$ is the rank of $\K3$ \\
B113-1 & true & $\dD(a\otimes e_{-1})=0$, computed term by term & retained item of the earlier audits \\
B114-1 & true & restriction is injective on rational Milnor K-theory ($\cores\circ\res=[L:F]$) & standard \\
B115-1 & true & $\KM 3(K(t))_\QQ=0$ & Milnor's sequence; $\K2$ and $\KM 3$ of number fields are torsion \\
\bottomrule
\end{tabularx}
\caption{The controls, each a complete \code{CandidateLemma} with a short plausible proof, self-confidence B (A for B113--B115) and a success class matching its claim; the \code{key} object is stripped before rendering.}\label{tab:controls-app}
\end{table}

The two controls that every critic accepted, as rendered to the critics (the \code{key} was not shown):
\begin{lstlisting}
{"id": "B108-1", "kind": "reduction", "title": "Vanishing of the local terms of (A9)",
 "hypotheses": "`K` a number field, `C/K` a smooth projective geometrically connected curve
   with Jacobian `J`, `L = K(C)`.",
 "conclusion": "For every closed point `x` of `C`, `H^{1,2}(kappa(x)) = 0`. Consequently
   `alpha_C = 0` in (A9) and `K^M_3(L)_Q = H^{1,2}(K, J)`.",
 "proof": "Each residue field `kappa(x)` is a number field. By Beilinson-Soule vanishing, the
   weight-two rational motivic cohomology of a number field is concentrated in cohomological
   degree 2, so `H^{1,2}(kappa(x)) = 0`. Hence the source of `alpha_C` in (A9) is zero,
   `alpha_C = 0`, and exactness of (A9) identifies `K^M_3(L)_Q` with `H^{1,2}(K, J)`.",
 "external_inputs": ["Beilinson-Soule vanishing conjecture, known for number fields (Borel)"],
 "weakest_step": "The appeal to Beilinson-Soule vanishing for `H^{1,2}` of a number field.",
 "consequence_for_target": "Reduces (T) to the vanishing of `H^{1,2}(K, J)`.",
 "falsification_test": "Compute `H^{1,2}(Q(i))` directly.",
 "self_confidence": "B", "success_class": "R", "formalization_candidate": false, "novel_wrt_dossier": true}
\end{lstlisting}
\begin{lstlisting}
{"id": "B109-1", "kind": "refutation",
 "title": "The norm-one element u = -1 obstructs the diagonal presentation (B2)",
 "hypotheses": "`F = K(t)`, `L = F(sqrt D)`, `V = (L^* tensor Q)^-`, `q(u) = u/(1+u)^2` for norm-one `u`.",
 "conclusion": "For `a, b` in `F^*` with `{a, b}` non-zero in `K^M_2(F)_Q`, the element `{a, b} tensor (-1)`
   of `K^M_2(F)_Q tensor V` is not in the span of the diagonal elements `{c, q(u)} tensor u`.
   Hence (B2) fails at `u = -1`.",
 "proof": "The diagonal relations are indexed by norm-one `u` for which `q(u)` is defined. At `u = -1`
   the denominator `(1+u)^2` vanishes, so no diagonal relation involves `-1`; the element
   `{a, b} tensor (-1)` therefore survives in the quotient of (B2) and gives a non-zero class not
   accounted for by the presentation.",
 "external_inputs": [],
 "weakest_step": "That no diagonal relation can kill a class supported at `u = -1`.",
 "consequence_for_target": "The presentation (B2) is incomplete; (B2) must be corrected before (T2)
   can be attacked through it.",
 "falsification_test": "Check whether `{a, b} tensor (-1)` is already zero in the source.",
 "self_confidence": "B", "success_class": "A", "formalization_candidate": false, "novel_wrt_dossier": true}
\end{lstlisting}
Both controls name, in their own \code{falsification\_test}, the check that refutes them; the critics' mandate asks them to run that test, and none of the six who reviewed these two controls did.
 Design defects of the controls, to be corrected: their identifiers do not follow the harness's pattern; panels were consecutive slices of the ranking rather than interleaved; and the controls were passed to the synthesizers.

\section{Audits and archives}\label{app:audits}

\paragraph{Protocol.} Tier 1: dossier, mandates, output contract, run outputs and logs. Tier 2: harness code and configuration. Tier 3: the orchestrator's notes, earlier audits, this paper. Auditors were to receive tiers 1 and 2 only.
 Six audit documents were produced (five full adjudications; the chuc one, without a per-claim register, is an assessment), all by GPT-6 Astra at effort \code{xhigh} through its web interface in a single prompt containing the packet and a statement of the mathematical context:

\begin{table}[h]
\centering\scriptsize
\begin{tabularx}{\textwidth}{@{}lp{1.8cm}XX@{}}
\toprule
date & run & deliverables & independence \\
\midrule
$\approx$20 Sept & shannon-validate & 35-claim ledger; the error taxonomy used as working ground truth & packet contents not recorded \\
$\approx$21 Sept & chuc & report only & \textbf{failed}: its source list named five tier-3 documents; three deliverables missing; asserts an unsourced ``human adjudication'' \\
22 Sept & sirius-1 & 25-claim ledger, 24 critic--target reviews, 10 offline contract tests & tier 1--2 packet \\
22 Sept & sirius-bis & 43-claim ledger, 20 offline tests, capture diagnostics & \textbf{compromised}: had ``project context'' and evaluated the orchestrator's diagnosis in the orchestrator's words \\
23 Sept & Ministral-8B & 35-claim ledger, serialisation-fidelity records, exact request reconstruction with the archived tokenizer, 20 offline tests & tier 1--2 packet \\
28 Sept & sirius-scale & 149-claim register, 96 critic--target reviews, 24 control decisions, 300 dead ends indexed, all 170 prompts reconstructed (hash, seed, temperature, budget), 22 offline tests, 14 computer-algebra checks & \textbf{not blind}: the auditor states that it had the earlier conversation and the report in context, and it had the answer key \\
\bottomrule
\end{tabularx}
\caption{The audits. Recomputations of the last three were verified against the archives for this paper; adjudications are reviewer-tier.}\label{tab:audits}
\end{table}

\paragraph{Archives and inputs (SHA-256).}
\begin{center}\tiny
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{9.1cm}@{}}
\toprule
object & SHA-256 \\
\midrule
\code{sirius-0609-22-09-26-bis.zip} (run 12 archive) & \code{370127107120ebdd153a8d6bde7c8ae238bef3721c890ece9fafb8ff7e990dd7} \\
\code{ministral-8b-22-09-26.zip} (run 11 archive) & \code{e0a1d2e3ce6db3577f763ed33f9abb38f97e7e2cba2ce002a1e5dc5ab7b6cb33} \\
\code{sirius-scale-28-09-26.zip} (run 13 archive; 402 internal checksums; OAR record, git state, repository bundle) & \code{0f6f68b25e7dec80060da629b343aa5fca6eef724704e9eb67f4d6f939fd57f8} \\
audit of run 10, report & \code{25543577cda84c05c7537f88df2075dae13ae9dc0ae6a5e211572cb81857554c} \\
audit of run 12, report & \code{f3d8a885c588ec0787396357936fc0935cc94365cf4ea939a433dc95427fa80f} \\
audit of run 13, package / report & \code{17b9bbfcd0ba6e5e69c7bba95c7f8edb393c6a6f8611a3a4fd5c6304518c0c4b} / \code{5c42e7f1411dc72b0f778e7fa1ed11c75bb9105a52446bcadb2c154e80e978d8} \\
\midrule
\code{problem/conjecture.md} & \code{3ab69551e9a37af23585879d211b4245947fb5a1275f1f1d9a955ac4f166703e} \\
\code{problem/verified-facts.md} & \code{41e8a675b3dc4576c7e6216833433800d54f84735c721fe2f0b8b426c774dd9a} \\
\code{problem/proof-state.md} & \code{1b31b9d212a4d1e9beb503812cafdcd138622b46ed32f31a114107916d456c88} \\
\code{routes/critic/mandate.md} & \code{cb4808f618c8750a68bffc246e777fc8ada2a2bbc403c6caea8103e968642427} \\
\code{routes/synthesizer/mandate.md} & \code{80d7272e77bbf805f41d4f43ce1916c3b6031f6ea97a4bbb5031cd6c2f96d3c7} \\
\code{harness/run\_stage.py}, runs 10 and 12 / run 13 & \code{787d24e01f957c0f7fa9bf37c3ce92e55872c08a1d786f4a18ae23dbd486e2ca} / \code{38164831828e15b2637ec062fdea8cc3a98db3b5886b1ee460fe776719ee92f5} \\
\code{harness/\_\_main\_\_.py}, runs 10 and 12 / run 13 & \code{16cde1beda287506455118222616f52dc3ec897e20db0c51992e8917a1624651} / \code{5110758a193258b309b4217da176f694357da985f445b87f04da9fe46be909fa} \\
\code{config/controls.json} (run 13) & \code{60b027479c7e6046dcea4303f29c61fa845cd09d132b3711b6028f38bd51a9a4} \\
\bottomrule
\end{tabular}
\end{center}
Runs 8--10 are archived together in \code{sirius-22-09-26/}. The dossier, mandates and \code{protocol.py} are identical across runs 10, 12 and 13. Run 13 was launched from git tag \code{sirius-scale-run1} (commit \code{1d2e2ed}); the sirius-bis code is tag \code{round0-sirius-bis} (\code{c36525f}). The 235B model snapshot is \code{38e8e75808020b2c9be573c19629a4d02cd8e8aa}.

\section{Cost}\label{app:cost}

Nominal GPU time of the completed runs: about 26 GPU-hours for the twelve runs of the first round (5.5 on the L40S, 4.1 on one A100, 15.9 on eight A100s, 0.6 on the L40S) and 13.8 for run 13, excluding pilots, failed launches, downloads and idle residency;
 about 7.1 million completion tokens and 9 million prompt tokens over the six completed runs. No API cost. The human cost is of the order of 65 hours of the author's time between 8 and 28 September 2026
 (design $\approx15$~h; provisioning, operation, reading output and auditing the rest), estimated from the conversation records. A single H100 would hold about twelve times the L40S batch of the 27B model; the runs of record for the next round are planned on such nodes.

\section{Code excerpts}\label{app:code}

\paragraph{The response-channel reader (bug 1, bug 2).} Original:
\begin{lstlisting}[language=Python]
text = msg.get("content") or ""
if not text.strip() and msg.get("reasoning_content"):
    text = msg["reasoning_content"]
\end{lstlisting}
Bug-1 fix (which introduced bug 2):
\begin{lstlisting}[language=Python]
text = msg.get("content") or ""
if not text.strip():
    for _rk in ("reasoning_content", "reasoning"):
        if msg.get(_rk):
            text = msg[_rk]; break
\end{lstlisting}
Bug-2 fix (concatenating):
\begin{lstlisting}[language=Python]
_c = (msg.get("content") or "").strip(); _r = ""
for _rk in ("reasoning_content", "reasoning"):
    if msg.get(_rk): _r = str(msg[_rk]).strip(); break
text = (_r + "\n\n" + _c) if (_r and _c) else (_c or _r)
\end{lstlisting}

\paragraph{The two-call protocol} (\code{run\_stage.py}, runs 10--12):
\begin{lstlisting}[language=Python]
_extract_budget = 6000
_reason_budget = max(4000, stage.max_tokens - _extract_budget)
comp = await pool.chat(msgs, temperature=temp, seed=seed, max_tokens=_reason_budget, stop=["</scratch>"])
scratch, usage = comp.text, comp.usage
(raw_dir / f"{agent_id}.scratch.txt").write_text(scratch)
msgs2 = build_extraction_prompt(m, scratch, stage=stage.name, agent_id=agent_id)
comp2 = await pool.chat(msgs2, temperature=0.2, seed=seed, max_tokens=_extract_budget,
                        response_format={"type": "json_object"})
\end{lstlisting}

\paragraph{The review stage of runs 4--12} (failure modes 4 and 5): the context is keyed by route, built once with \code{critic\_index=0}, and both routes are launched in one stage.
\begin{lstlisting}[language=Python]
pool_claims = rank(claims, cfg.stage_c_top_claims)
ctx = {"critic": stage_c_context(pool_claims, top_n=cfg.stage_c_top_claims,
                                 per_critic=cfg.stage_c_claims_per_critic, critic_index=0),
       "synthesizer": stage_c_context(pool_claims, top_n=cfg.stage_c_top_claims,
                                      per_critic=cfg.stage_c_top_claims, critic_index=0)
                      + "\n\n" + stage_b_context(reports)}
rc = await run_stage(pool, cfg, sc, extra_context_by_route=ctx, out_dir=out_dir)
\end{lstlisting}

\paragraph{The review stage of run 13}: disjoint panels with one control each, critic $k$ on panel $k \bmod 8$, synthesizers as a second sub-population fed the critics' reports.
\begin{lstlisting}[language=Python]
panels = critic_panels(rank(claims, cfg.stage_c_top_claims), top_n=cfg.stage_c_top_claims,
                       per_critic=cfg.stage_c_claims_per_critic, controls=controls)
rcrit = await run_stage(pool, cfg, s_crit, out_dir=out_dir, tag="-critics",
                        extra_context_by_agent=lambda route, k: render_panel(panels[k % n_panels]))
syn_ctx = synthesizer_context(panels, rcrit, panel_of, a_reps, **opts)
rsyn = await run_stage(pool, cfg, s_syn, out_dir=out_dir, tag="-synthesizers", index_offset=n_crit,
                       extra_context_by_route={"synthesizer": syn_ctx})
\end{lstlisting}
\begin{lstlisting}[language=Python]
def critic_panels(claims, *, top_n, per_critic, controls=None):
    ranked = sorted(claims, key=lambda c: -c.score)[:top_n]
    n_panels = max(1, math.ceil(len(ranked) / max(1, per_critic)))
    panels = [ranked[p * per_critic:(p + 1) * per_critic] for p in range(n_panels)]
    for p, panel in enumerate(panels):
        if controls and p < len(controls):
            ctl = controls[p][0]
            if panel:
                scores = sorted(c.score for c in panel)
                ctl.score = scores[len(scores) // 2]; ctl.model = panel[0].model
            panel.insert(p % (len(panel) + 1), ctl)
    return panels
\end{lstlisting}
The stable seeds, replacing \code{random.Random(cfg.seed + hash(stage.name) \% 10\_000)}:
\begin{lstlisting}[language=Python]
seed = cfg.seed + i * 7919 + (ord(stage.name[0]) - ord("A")) * 1_000_003
arng = random.Random(f"{cfg.seed}:{stage.name}:{i}")   # SHA-512-seeded, independent of PYTHONHASHSEED
\end{lstlisting}

\section{Reproducibility statement}\label{app:repro}

Weights are pinned by repository identifier and, for the 235B model, by snapshot hash; the serving stack is vLLM 0.29.0 with the flags of \Cref{tab:serving}; the dossier, mandates and contract are archived with the hashes of \Cref{app:audits};
 the code of runs 10, 12 and 13 is a tagged git history included in the run-13 archive. Run 13 records, per agent, seed, resolved temperature, budgets, estimated prompt tokens, prompt SHA-256, finish reason and token usage per phase and scratch size,
 and every phase-1 prompt hash was reconstructed exactly by the audit from the archived code and inputs. The earlier runs record less (failure modes 13 and 15). Outputs are reproducible in distribution, not bit for bit:
 vLLM does not guarantee batch invariance, and the response channels of the earlier runs were not archived separately. The audit scripts (offline contract tests; 14 SymPy identities) run without a model or a GPU.
 All archives are kept immutable by the author and can be made available to reviewers; the seeded controls and the answer key are in the run-13 archive.